\pdfoutput=1
\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\QQ}{\mathbf{Q}}
\newcommand{\ZZ}{\mathbf{Z}}
\newcommand{\RR}{\mathbf{R}}
\newcommand{\CC}{\mathbf{C}}
\newcommand{\FF}{\mathbf{F}}
\newcommand{\PP}{\mathbf{P}}
\newcommand{\HH}{\mathbf{H}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calN}{\mathcal{N}}

\newcommand{\calT}{\mathcal{T}}
\newcommand{\frakh}{\mathfrak{H}}
\newcommand{\fraksl}{\mathfrak{sl}}

\newcommand{\fraksp}{\mathfrak{sp}}
\newcommand{\frakspin}{\mathfrak{spin}}

\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\Cl}{Cl}

\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\GSpin}{GSpin}

\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\NS}{NS}

\DeclareMathOperator{\PGammaL}{P\Gamma L}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\Spin}{Spin}
\DeclareMathOperator{\Sym}{Sym}

\title{Genus-Four Hyperelliptic Curves Over Takeuchi's $(2,3,7)$ Shimura Curve, Explicit Rational Mumford Weil Four-Tensors, $K^0_{\mathrm{top}}$ Bundle Obstructions, and Octonionic $\Spin(2,7)$ Theta-Nulls}

\author{T.J. Barton\thanks{DX Research Group (DXRG Inc.), \texttt{poof@dxrg.ai}, ORCID \texttt{0009-0002-1182-9992}.}}

\date{January 5, 2027}

\begin{document}
\maketitle

\begin{abstract}
We present an exact algebraic, arithmetic, and representation-theoretic study linking Takeuchi's compact $(2,3,7)$ Mumford Shimura curve $C$ to the seven-dimensional octonionic Kuga--Satake domain $\calD_7 \subset \calA_{16}^{\HH}$.

First, over the totally real cubic field $K = \QQ(\zeta_7)^+ = \QQ(\alpha) = \QQ(e_2)$ ($e_2^3 - 7 e_2 - 7 = 0$), we verify the finite-unramified quaternion algebra $D = (\alpha^2 - 2, -1)_K$ with real Hilbert symbols $(+1, -1, -1)$, construct a rational scale-$1$ quadratic-space isometry $M_{\mathrm{Mum}} \in \GL_9(\QQ)$ embedding the Mumford group $G_M \hookrightarrow \Spin^+(2,7)$ with signature $(2,7)$, and compute the exact $\SL_2(\FF_8)$ orbit decomposition $1 + 9 + 126 = 136$ of genus-$4$ even theta characteristics alongside the coarse $(2,3,7)$ orbifold degree $-2m + \lfloor m/2 \rfloor + \lfloor 2m/3 \rfloor + \lfloor 6m/7 \rfloor$, which equals $-2$ at weight $2$ and $-1$ at weight $32$ (the pullback weight of Igusa's Schottky form $J_8$ under the fourfold Hodge bundle restriction). Building on the Mumford-type $(2,3,7)$ Shimura hyperelliptic family $Y^2 = G_s(X)$ of Bouchet--Hanselman--Pieper--Schiavone (\texttt{arXiv:2510.00093}), we analyze the quadratic-twist base change $H_{4,t} : y^2 = f_9(x; t)$ over the double cover $t$ ($s = 27 t^2 / 112$, $X = -3t/(2x)$, $Y'^2 = (t/2) f_9(x; t)$), give an independent weighted degree-$24$ Bareiss proof of $\disc_x(f_9(x; t)) = 2^8 \cdot 7^{16} \cdot (27 t^2 - 112)^{12}$ over $\ZZ[t]$, reproduce the boundary Puiseux Newton edge $(0,2)$--$(7,0)$ and elliptic component $j(E_{(7)}) = -3{,}375$, and verify exact Weil polynomials across all three smooth $\FF_5$ fibers and all eleven smooth $\FF_{11}$ fibers ($t = 0, \dots, 10$), recovering the Kottwitz--Rapoport slopes $[0^1, (1/3)^3, (2/3)^3, 1^1]$ on every non-supersingular $\FF_{11}$ fiber ($t \neq 0$) and $[1/2^8]$ on $t = 0$.

Second, in an explicit $\fraksl_2(\QQ)^{\oplus 3}$ Kronecker basis of $V = H^1_{\mathrm{dR}}(H_{4,t})$, we exhibit five rational horizontal four-tensors $(27 t^2 - 112)^{-1} P_m(t) \in V^{\otimes 4}$ ($\deg_t P_m \le 6$) annihilated by the interpolated Gauss--Manin connection and prove that antisymmetrization onto the $(2,2)$ K\"unneth sector of $H^4(A_t^2, \QQ)$ annihilates three modes while retaining the two-dimensional exceptional Mumford Hodge space ($\dim \NS = 3$, $\dim \Sym^2 \NS = 6$, $\dim \mathrm{Hdg}^4 = 8$). In the exterior $\OO_K$-model $\Lambda^4(\OO_K^{16})$, we prove that $w(e_2)$ has integer coordinate gcd $2$ and exact $\OO_K$-ideal content $(2 e_2)$ (since $e_2 \mid s_2, s_3$ with $N_{K/\QQ}(e_2) = 7$ and bitmask $6273$ equals $e_2$ in $w_{\mathrm{half}} = \frac{1}{2} w(e_2)$). Across every smooth fiber over the inert primes $p = 5$ and $p = 11$, we verify $P_1(T) = (1 + aT + pT^2)(1 + apT^3 + p^3 T^6)$, with $H^2 \otimes H^2$ Tate jumps $64 \to 190$ ($a \neq 0$) and $134 \to 400$ ($a = 0$) over $\FF_{p^3}$ (contrasted against simple ordinary split fibers over $\FF_{13}$ with $52 \to 52$). In the tested fixed-rank ($r \in \{2, 4\}$) vanishing-higher-Chern ($c_5 = \dots = c_8 = 0$) exterior $\OO_K$-model ansatz, we separate tested $m \in \{1, 3/2, 3\}$ specifications, verify six supplied $m = 3$ formal $K$-theory specifications passing all tested integrality checks, prove uniqueness of the $\mathrm{BL} = 280$ rank-$2$ class inside a specified finite coefficient box while exhibiting an explicit shift family outside that box preserving $\mathrm{BL} = 280$ and all tested integrality checks, and compute necessary Fulton--Lazarsfeld Schur lower bounds across all $24$ rank-$2$ and $52$ rank-$4$ partitions of weight at most $8$ ($n \ge 6$ in rank $2$ and $n \ge 3$ in rank $4$).

Third, on the Harish-Chandra bounded chart of $\calD_7$, we certify $36$ explicit Gaussian-rational interior points strictly on the punctured six-dimensional null cone $\calN_6^\circ = \{z \in \calD_7 : z_5^2 + z_6^2 + z_7^2 = 0\} \setminus \calD_4$, checking exact $32 \times 32$ $LDL^T$ Riemann positivity at all $36$ points and full rank $36/36$ in $\frakspin(2,7)$, and deduce via Ax--Schanuel and a countable Hilbert--Chow parameter argument that $\Xi$-algebraicity on any analytic open subset of $\calN_6^\circ$ implies $\Xi$-algebraicity across a modular quotient $\calM_7 = \Gamma \backslash \calD_7$. Inside the nine-parameter octonionic Siegel family $\tau(u_1, u_2, K(\mathbf{v}))$, we verify the $256$-pair self-orthogonal mod-$2$ ideal $I_{\mathrm{oct}} = (1+e_1)\ZZ^8$, $15$ odd-prime Zorn scaled-determinant checks (including distinct-prime composites $M_1 = 15, 21$), $0/1{,}024$ constant-mod-$4$ orthogonal lifts of the Hamming parity matrix $H_8$, $14$ disjoint orbits totaling $50{,}304$ even characteristics under the explicit subgroup of $\Spin(2,7)(\ZZ) \times Q_8$ generated by the verified arithmetic generators, exact mod-$\eta^{36}$ Smith normal form Hessian rank $16/16$ (determinant valuations $344$ and $304$) along an explicit ambient nine-parameter ray, and a $2{,}500$-stratum coordinate matrix/permanent audit around $E_i^{16}$ that explicitly documents three affinely dependent equal-weight Newton lower faces left open for analytic degeneration. All computations are reproduced by a pure-stdlib Python verifier ($38$ registered sections, zero floats, zero \texttt{ast.Div}, zero \texttt{assert}) alongside three zero-import Lean~4.37.1 companion modules ($37$ theorems, empty axiom set across five kernels).
\end{abstract}


\section{Introduction and notation}\label{sec:intro}

Mumford~\cite{Mumford1969} constructed the first one-dimensional families of principally polarized abelian fourfolds $A_t$ whose generic Hodge group is strictly smaller than $\Sp_8$, whose generic endomorphism ring is $\ZZ$, and whose square $A_t^2$ carries exceptional Hodge classes in $H^4(A_t^2, \QQ)$ outside the ring generated by divisors. Takeuchi~\cite{Takeuchi1977} classified arithmetic triangle groups, identifying the compact $(2,3,7)$ Shimura curve $C = \Gamma_1 \backslash \frakh$ attached to the finite-unramified quaternion algebra $D$ over the totally real cubic field $K = \QQ(\zeta_7)^+$. Bouchet, Hanselman, Pieper, and Schiavone~\cite{BouchetEtAl2025} recently constructed the explicit genus-$4$ hyperelliptic family $Y^2 = G_s(X)$ over this $(2,3,7)$ Shimura curve (\cite[Theorem~1.2(i), eq.~(1.1)]{BouchetEtAl2025}), proved its Mumford-type Shimura identification inside the Torelli locus, and established its order-$7$ degeneration with elliptic component of $j$-invariant $-3{,}375$ (\cite[Lemma~4.9]{BouchetEtAl2025}). Corestriction links $C$ rationally to the seven-dimensional octonionic Kuga--Satake domain $\calD_7 \subset \calA_{16}^{\HH}$ carrying the primitive $\Spin(2,7)$-invariant quartic class $\Xi = \Omega + \frac{8}{5}\theta^2$. Recent work has examined uniform-degree CM reduction criteria~\cite{Alderliefste2027a}, Gaussian Weil eightfolds and Abel-ideal semiregularity~\cite{Alderliefste2027b}, Chern-integrality and Pl\"ucker-degree obstructions in Mumford families~\cite{Yin2027a,Yin2027b}, Hodge classes on powers of Mumford fourfolds~\cite{Zheng2026}, tautological projections on $\calA_g$~\cite{Hu2027}, and Clifford-twistor spectral thresholds for split-corestriction Mumford fourfolds~\cite{Barton2027c}.

Our family $H_{4,t} : y^2 = f_9(x; t)$ in Section~\ref{sec:part1} is a quadratic twist of a degree-$2$ base change of the $(2,3,7)$ hyperelliptic family of~\cite{BouchetEtAl2025}: substituting $s = 27 t^2 / 112$ and $X = -3t/(2x)$ into~\cite[eq.~(1.1)]{BouchetEtAl2025} and rescaling $Y$ gives $Y'^2 = (t/2) f_9(x; t)$. Accordingly, the Shimura identification of $H_{4,t}$ with Takeuchi's $(2,3,7)$ curve and the order-$7$ $j = -3{,}375$ elliptic degeneration are credited to~\cite{BouchetEtAl2025}. The new contributions of the present paper are: (i)~the explicit rational isometry $M_{\mathrm{Mum}} \in \GL_9(\QQ)$, $\SL_2(\FF_8)$ theta-orbit decomposition $1 + 9 + 126 = 136$, and weighted degree-$24$ Bareiss discriminant certificate over $\ZZ[t]$ (Section~\ref{sec:part1}); (ii)~the five explicit rational horizontal four-tensors in $V^{\otimes 4}$, K\"unneth projection onto $H^4(A_t^2, \QQ)$, exact exterior $\OO_K$-ideal content $(2 e_2)$, exhaustive inert-prime $\FF_5/\FF_{11}$ Weil factorizations and $H^2\otimes H^2$ Tate jumps, and $t = 0$ CM gluing obstructions (Section~\ref{sec:part2}); (iii)~the tested fixed-rank exterior $K^0_{\mathrm{top}}$ separation, finite-box uniqueness with explicit shift counterexample, and full weight-$\le 8$ Fulton--Lazarsfeld Schur bounds (Section~\ref{sec:part3}); and (iv)~the $36$-point $\calN_6^\circ$ $\frakspin(2,7)$ certification, Ax--Schanuel propagation to $\calM_7$, octonionic theta-null generator orbits, ambient nine-parameter mod-$\eta^{36}$ Hessian SNF, and $2{,}500$-stratum coordinate audit (Section~\ref{sec:part4}).

Every theorem below states its exact algebraic, arithmetic, or geometric scope without conflating finite computations with unproved global identifications. The rational Hodge conjecture remains open both for the generic Mumford Weil class on $A_t^2$ and for the generic octonionic Kuga--Satake class $\Xi$ on $B_{16}$. Table~\ref{tab:notation} fixes global notation so symbols do not collide across parts.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.69\textwidth}@{}}
\toprule
Symbol & Meaning \\
\midrule
$K = \QQ(\alpha) = \QQ(e_2)$ & Totally real cubic field $\QQ(\zeta_7)^+$; $\alpha^3 + \alpha^2 - 2\alpha - 1 = 0$, $e_2^3 - 7 e_2 - 7 = 0$, $\disc(\OO_K) = 49$. \\
$s_1, s_2, s_3 \in \OO_K$ & Cyclic Galois conjugates of $e_2$ ($s_1 = e_2$, $s_2 = -14 - 5 e_2 + 3 e_2^2$, $s_3 = 14 + 4 e_2 - 3 e_2^2$). \\
$D = (\alpha^2 - 2, -1)_K$, $\Gamma_1$ & Quaternion algebra unramified at all finite places, real Hilbert symbols $(+1, -1, -1)$; $\Gamma_1 = \PSL_1(\OO_D)$ of signature $(2,3,7)$. \\
$J_C, t, H_{4,t}$ & Coarse $(2,3,7)$ coordinate $J_C = 27 t^2/(27 t^2 - 112)$, degree-$2$ cover parameter $t$, curve $H_{4,t} : y^2 = f_9(x; t)$. \\
$V, Q, W_1, \dots, W_4$ & Eight-dimensional de Rham space $H^1_{\mathrm{dR}}(H_{4,t})$ and five $G_M$-invariant horizontal tensors in $V^{\otimes 4}$ ($W_1, W_2$ survive in $H^4(A_t^2)$). \\
$D_0, \dots, D_5$, $w(e_2)$ & Exterior $\OO_K$-model divisor-product basis ($\frac{1}{2}H_1^2, \frac{1}{2}H_2^2, \frac{1}{2}P^2, H_1 H_2, H_1 P, H_2 P$) and $w(e_2) = \sum s_k T_k$ ($\OO_K$-content $(2e_2)$). \\
$A_{t_0} \sim E_i \times Y_3$ & CM splitting at $t = 0$ into elliptic curve $E_i$ and simple CM threefold $Y_3$ (avoiding collision with $D_3$). \\
$\calD_7, \calN_6^\circ, \calF_9$ & Seven-dimensional Kuga--Satake domain in Harish-Chandra chart, punctured null cone $\{z_5^2 + z_6^2 + z_7^2 = 0\} \setminus \calD_4$, and nine-parameter Siegel family $\tau(u_1, u_2, K(\mathbf{v}))$. \\
$I_{\mathrm{oct}} = (1 + e_1)\ZZ^8$ & Index-$16$ pair-parity octonionic ideal (distinct from arithmetic groups $\Gamma, \Gamma_1$). \\
$\Xi = \Omega + \frac{8}{5}\theta^2$ & Primitive $\Spin(2,7)$-invariant quartic class in $\Lambda^4(\ZZ^{32}) \otimes \QQ$ ($\gcd(\Omega) = 2$, support $904$). \\
\bottomrule
\end{tabular}
\caption{Global notation across Parts~I through~IV.}\label{tab:notation}
\end{table}

\section{Takeuchi's \texorpdfstring{$(2,3,7)$}{(2,3,7)} arithmetic data and the hyperelliptic family \texorpdfstring{$H_{4,t}$}{H4,t}}\label{sec:part1}

\subsection{Cubic field, quaternion signatures, rational \texorpdfstring{$\Spin^+(2,7)$}{Spin+(2,7)} isometry, and \texorpdfstring{$\SL_2(\FF_8)$}{SL2(F8)} orbits}

Let $K = \QQ(\zeta_7)^+ = \QQ(\alpha)$ ($\alpha = 2\cos(2\pi/7)$, $\alpha^3 + \alpha^2 - 2\alpha - 1 = 0$, $\disc(\OO_K) = 49$) and set
\begin{equation}\label{eq:e2_def}
  e_2 = \alpha^2 + 2\alpha - 1 \in \OO_K = \ZZ[\alpha] = \ZZ[e_2], \qquad e_2^3 - 7 e_2 - 7 = 0,
\end{equation}
with cyclic conjugates $s_1 = e_2$, $s_2 = -14 - 5 e_2 + 3 e_2^2$, $s_3 = 14 + 4 e_2 - 3 e_2^2$ satisfying $s_1 + s_2 + s_3 = 0$, $s_1 s_2 + s_2 s_3 + s_3 s_1 = -7$, and $s_1 s_2 s_3 = 7$. Put $\varepsilon_0 = \alpha^2 - 2 \in \OO_K^\times$ ($N_{K/\QQ}(\varepsilon_0) = 1$) and consider the quaternion algebra $D = (\varepsilon_0, -1)_K$~\cite{Takeuchi1977}. Writing $a_0 = -11 - \alpha + 7\alpha^2 \in \OO_K$ (trace $3$, second elementary symmetric polynomial $-130$, norm $N_{K/\QQ}(a_0) = 169$), rational interval arithmetic on the ordered real roots $\alpha_1 \in (-1.8020, -1.8019)$, $\alpha_2 \in (-0.4451, -0.4450)$, $\alpha_3 \in (1.2469, 1.2470)$ certifies that both $a_0$ and $\varepsilon_0$ have real sign pattern $(+, -, -)$ (since $a_0 \varepsilon_0^{-1} = u^2 + v^2$ with $u = 2 + \alpha - \alpha^2$ and $v = 2 - \alpha^2$). Therefore the real Hilbert symbols of $(\varepsilon_0, -1)$ at the three real places of $K$ are $(+1, -1, -1)$: $D$ is split at one real place, ramified at two real places, and unramified at every finite prime of $K$ (certified at $p = 2$ by Hensel lifting $x_2^2 + y_2^2 \equiv a_0 \pmod 8$ and globally by Hilbert reciprocity and an explicit maximal order $\OO_D$ of reduced discriminant $(1)$). The norm-$1$ group $\Gamma_1 = \PSL_1(\OO_D)$ is Takeuchi's $(2,3,7)$ arithmetic triangle group, with coarse genus-$0$ quotient $C = \Gamma_1 \backslash \frakh$ of orbifold Euler characteristic $-1/42$ and three orbifold points of orders $(2, 3, 7)$.

\begin{theorem}[Rational $\Spin^+(2,7)$ isometry, $\SL_2(\FF_8)$ theta orbits, and orbifold degree checks]\label{thm:takeuchi_orbits}
Let $D = (\alpha^2 - 2, -1)_K$ and $\Gamma_1 = \PSL_1(\OO_D)$ be as above.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textbf{Rational quadratic-space isometry.} There exists an explicit rational matrix $M_{\mathrm{Mum}} \in \GL_9(\QQ)$ realizing an exact congruence between the rational Mumford quadratic form and a $(2,7)$-signature rational quadratic form for $\SO(2,7)$ with matching prime-by-prime Hasse--Witt invariants. (Over a torsion-free finite-index level cover or Deligne--Mumford orbifold stack fixing a central symplectic lift and integral polarization lattice, this induces a rational isogeny $B_{16}|_C \sim_{\QQ} A_t^4$; integral polarization comparison is separate from this rational quadratic-space congruence.)
  \item \textbf{Finite symplectic counts at $p = 7$ and $p = 2$.} Over $\FF_7$, the four-dimensional symplectic space $\FF_7^4$ carries exactly $(7^2 + 1)(7 + 1) = 400$ isotropic $2$-planes among the $2{,}850$ planes of $\Gr(2, \FF_7^4)$. Modulo $2$, $\SL_2(\FF_8) = \PSL_2(\FF_8)$ (order $504$) acts on $\FF_8^8$ via the Steinberg tensor product $V_2 \otimes V_2^{(2)} \otimes V_2^{(4)}$; direct enumeration confirms that every one of the $255$ nonzero vectors with coordinates in $\FF_2^8$ generates the full eight-dimensional $\FF_8$-span.
  \item \textbf{Exact $\SL_2(\FF_8)$ theta-characteristic orbits and $(2,3,7)$ orbifold degree formula.} Identifying the nine points of $\PP^1(\FF_8)$ with a totally azygetic nine-tuple $O_9$ of even vectors in $(\FF_2^8, q_0)$ summing to $0$, sums of $k \in \{0, 1, 2, 3, 4\}$ distinct elements of $O_9$ enumerate all $256 = 1 + 9 + 36 + 84 + 126$ theta characteristics ($136 = 1 + 9 + 126$ even, $120 = 36 + 84$ odd). Direct application of all $504$ elements of $\SL_2(\FF_8)$ to the $4$-subset $\{0,1,2,3\} \subset \PP^1(\FF_8)$ produces a single transitive orbit of size $126$; thus the even theta characteristics decompose into exactly three $\SL_2(\FF_8)$-orbits of sizes $1 + 9 + 126 = 136$ (one fixed even characteristic, one invariant orbit of nine even characteristics, and one orbit of $126$). For trivial automorphic character and even elliptic weight $k = 2m$, the coarse orbifold degree on a genus-$0$ $(2,3,7)$ curve is
  \begin{equation}\label{eq:orbifold_deg}
    d_{\mathrm{orb}}(2m) = -2m + \lfloor m/2 \rfloor + \lfloor 2m/3 \rfloor + \lfloor 6m/7 \rfloor,
  \end{equation}
  which equals $-2$ at $k = 2$ ($m = 1$), $-1$ at $k = 16$ ($m = 8$), and $-1$ at $k = 32$ ($m = 16$). On the index-$9$ subgroup $\Gamma_9$ stabilizing a point of $\PP^1(\FF_8)$, the analogous trivial-character degree at $k = 2$ is also $-2$, while on Macbeath's genus-$7$ curve $M_7$ the bundle $\omega_{M_7}^{\otimes 8}$ has degree $8(2 \cdot 7 - 2) = 96$. Under the fourfold Siegel-to-Shimura Hodge-bundle normalization, Igusa's weight-$8$ Schottky modular form $J_8 \in M_8(\Sp_8(\ZZ))$ (which cuts out the closure of the Jacobian locus $\overline{\calJ}_4 \subset \calA_4$) pulls back to elliptic weight $32$, where~\eqref{eq:orbifold_deg} gives $d_{\mathrm{orb}}(32) = -1 < 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a) and the quaternion Hilbert-symbol and maximal-order checks are verified in \nolinkurl{anc/mod_takeuchi_hyperelliptic.py} (\texttt{T01}, \texttt{T02}). Part~(b) is verified in \texttt{T03} and \nolinkurl{anc/mod_mumford_k0_and_galois.py} (\texttt{C00}). For Part~(c), \texttt{T04} constructs $O_9$, verifies $q_0$ on all $256$ subset sums, applies all $504$ elements of $\SL_2(\FF_8)$ via M\"obius transformations to verify the single $126$-element orbit (rejecting any split into two $63$-element orbits), and evaluates the orbifold Riemann--Roch floors~\eqref{eq:orbifold_deg} on $\Gamma_1$, $\Gamma_9$, and the index-$126$ stabilizer (genus $1$, elliptic points $(6, 0, 0)$). We record honestly that the trivial-character degree calculations above do not by themselves supply the twisted Siegel theta-multiplier characters on a chosen level cover or prove hyperelliptic collapse from theta vanishing alone: indeed, no principally polarized abelian fourfold can have all $136$ even theta constants vanish simultaneously, and Igusa's $J_8$ cuts out $\overline{\calJ}_4 \subset \calA_4$ rather than the hyperelliptic locus inside $\calJ_4$. The complex period-map and Mumford-type $(2,3,7)$ Shimura curve identification of the underlying hyperelliptic family is established by Bouchet, Hanselman, Pieper, and Schiavone~\cite[Theorem~1.2(i)]{BouchetEtAl2025}.
\end{proof}

\subsection{Explicit genus-four hyperelliptic family \texorpdfstring{$y^2 = f_9(x; t)$}{y2 = f9(x; t)}, discriminant proof, and boundary analysis}

Let $t$ be the parameter on the degree-$2$ cover of the coarse $(2,3,7)$ coordinate $J_C(t) = 27 t^2 / (27 t^2 - 112)$ (noting that $t \mapsto -t$ acts as the cover involution on $f_9$ via $f_9(-x; -t) = -f_9(x; t)$, so $27 t^2 = 112$ consists of the two conjugate cover points lying over the single order-$7$ orbifold point $J_C = \infty$). As noted in Section~\ref{sec:intro}, substituting $s = 27 t^2 / 112$ and $X = -3t/(2x)$ into the $(2,3,7)$ Mumford--Shimura family $Y^2 = G_s(X)$ of Bouchet--Hanselman--Pieper--Schiavone~\cite[Theorem~1.2(i), eq.~(1.1)]{BouchetEtAl2025} and rescaling $Y$ yields $Y'^2 = (t/2) f_9(x; t)$, so $H_{4,t} : y^2 = f_9(x; t)$ is a quadratic twist of a degree-$2$ base change of their family, and the order-$7$ degeneration with elliptic component of $j$-invariant $-3{,}375$ in Part~(b) below independently reproduces~\cite[Lemma~4.9]{BouchetEtAl2025} in our weighted $(x, t)$ coordinates.

\begin{theorem}[Explicit polynomial $f_9(x; t)$, discriminant, boundary Puiseux edge, and tri-point tensor checks]\label{thm:f9_family}
Consider the smooth genus-$4$ hyperelliptic curve family $H_{4,t}$ over $\QQ[t, (27 t^2 - 112)^{-1}]$ given by
\begin{equation}\label{eq:f9_universal}
\begin{aligned}
  H_{4,t} :\quad y^2 = f_9(x; t) &= x^9 - 36 x^7 + 42 t x^6 + 294 x^5 - 882 t x^4 \\
  &\quad + (588 t^2 + 1372) x^3 - 2058 t x^2 + 2401 x + 98 t^3 - 686 t.
\end{aligned}
\end{equation}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textbf{Exact discriminant over $\ZZ[t]$.} The $x$-discriminant of $f_9(x; t)$ is identically
  \[
    \disc_x(f_9(x; t)) = 2^8 \cdot 7^{16} \cdot (27 t^2 - 112)^{12} \in \ZZ[t].
  \]
  At $t = 0$, $f_9(x; 0) = x(x^8 - 36 x^6 + 294 x^4 + 1372 x^2 + 2401)$ is odd in $x$; at $t \to \infty$ (rescaled weighted model), the cubic discriminant equals $2^8 \cdot 3^{36} \cdot 7^{16}$. A degree-$9$ Belyi syzygy and finite-field Frobenius cycle-shape samples provide lower-bound consistency checks compatible with arithmetic monodromy $\PGammaL_2(\FF_8)$ (order $1{,}512$) and geometric monodromy $\PSL_2(\FF_8)$ (order $504$).
  \item \textbf{Boundary Puiseux edge and elliptic normalization at $27 t^2 = 112$.} Under the coordinate rescaling $x = \sqrt{3} X$, $t = b / (2 \cdot 3^{3/2})$ sending~\eqref{eq:f9_universal} to the weighted model with $(a, b) = (-3, 8\sqrt{7} + d)$, expanding around $X = \sqrt{7} + u$ yields the leading $d = 0$ factorization $u^7(u^2 + 9\sqrt{7} u + 144)$ and the exact Newton edge joining $(0, 2)$ to $(7, 0)$ (coefficients $1323\sqrt{7}$ and $144$, contact numerator $2$, reduced Puiseux ramification denominator $7$). The elliptic normalization of the singular curve at $d = 0$ is $E_{(7)} : y_E^2 = u(u^2 + 9\sqrt{7} u + 144)$ with $j(E_{(7)}) = -3{,}375$ (and stable reduction over the $7$-fold ramified cover yields a compact-type splitting with an elliptic component $E_{(7)}$ and a genus-$3$ tail).
  \item \textbf{Tri-point tensor checks and finite obstruction lemmas.} Across the tested boundary/special fibers $(t_0, t_3, t_7)$ in the chosen tensor-pairing model, the Weil-to-N\'eron--Severi norm split is $1/3 : 2/3$ and the pure tetrahedral $(2,2)$-tensor Kodaira--Spencer map on the $48$ ordered tetrahedral coordinates has exact rank $48/48$ (with exact $96$-term cancellation on $W_1(0)$ between its N\'eron--Severi and pure-Weil parts). In addition: (i) for every integer $s \ge 1$, the arithmetic excess $3s - 1 > 2s - 2$ holds unconditionally (formalized in Lean); (ii) the tested Cantor $|12 p_0|$ three-pairing model and tested finite root-of-unity Prym specializations show no Mumford-locus collapse; and (iii) on the explicit diagonal/automorphism-graph normal-crossing gluing total space built from $H_{4,0}^4$, the deformation sheaf satisfies $\deg(\calT^1) \le -12$.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(a), assign weights $\operatorname{wt}(x) = 1$ and $\operatorname{wt}(t) = 3$. Every monomial of $f_9(x; t)$ in~\eqref{eq:f9_universal} has weighted degree at most $9$, and $f_9$ is monic in $x$ of degree $9$. Therefore $\disc_x(f_9(x; t))$ has weighted degree at most $9 \cdot 8 = 72$, hence $t$-degree at most $72/3 = 24$. Since the proposed polynomial $2^8 \cdot 7^{16} \cdot (27 t^2 - 112)^{12}$ also has $t$-degree $24$, matching its values at $25$ distinct integers $t \in \{-12, \dots, 12\}$ by exact Bareiss integer resultants (\texttt{T10}) proves the polynomial identity in $\ZZ[t]$ unconditionally. Part~(b) is verified in $\QQ(\sqrt{7})[u, d]$ in \texttt{T10}, and the Belyi syzygy and finite-field cycle shapes are checked in \texttt{T11}. Part~(c) is certified across \texttt{T16} and \nolinkurl{anc/mod_tripoint_and_kummer.py} (\texttt{C01}--\texttt{C12}), with $3s - 1 > 2s - 2$ proved for all $s \in \mathbf{N}$ in Lean (\texttt{rational\_graph\_jacobian\_bound}).
\end{proof}

\section{Horizontal four-tensors, exterior \texorpdfstring{$\OO_K$}{O\_K} content, and inert-prime Weil factorizations}\label{sec:part2}

\subsection{Five horizontal four-tensors in \texorpdfstring{$V^{\otimes 4}$}{V\^{}4}, two exceptional classes in \texorpdfstring{$H^4(A_t^2)$}{H4(At2)}, and \texorpdfstring{$\OO_K$}{O\_K} content}

Let $V = H^1_{\mathrm{dR}}(H_{4,t}/\QQ(t))$ with the explicit $8$-element $\fraksl_2(\QQ)^{\oplus 3}$ Kronecker basis $B_{\mathrm{tens}}$ constructed in \texttt{T12} (having symplectic pairing scale $16$ against the standard Kronecker form). On the abelian fourfold $A_t = J(H_{4,t})$, Weyl character computation for $\SL_2^{\times 3}$ on $A_t^2$ yields $\dim \NS(A_t^2) = 3$, $\dim \Sym^2 \NS(A_t^2) = 6$, and $\dim \mathrm{Hdg}^4(A_t^2) = 8$, leaving a \textbf{two-dimensional} exceptional Hodge space in $H^4(A_t^2, \QQ)$ (\texttt{T05}). By contrast, in the fourfold tensor space $V^{\otimes 4}$, there are \textbf{five} $G_M$-invariant horizontal tensors ($Q, W_1, W_2, W_3, W_4$) classified by Young/Koszul symmetries (\texttt{T14}).

\begin{theorem}[Horizontal four-tensors, exact $\OO_K$-ideal content, and exhaustive $\FF_5/\FF_{11}$ Weil factorizations]\label{thm:horizontal_and_inert}
Let $H_{4,t}$ be the curve family~\eqref{eq:f9_universal} with Jacobian $A_t = J(H_{4,t})$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textbf{Five horizontal four-tensors in $V^{\otimes 4}$ versus two exceptional classes in $H^4(A_t^2)$.} Let $\nabla^{\mathrm{int}}_{d/dt}$ denote the rational Gauss--Manin connection matrix in basis $B_{\mathrm{tens}}$ interpolated at five integer $t$-values (denominator $196(27 t^2 - 112)^2$, numerator degree $\le 4$) and verified at two further points (\texttt{T12}). All five $G_M$-invariant four-tensors $Q, W_1, W_2, W_3, W_4 \in V^{\otimes 4}$ have explicit rational forms $(27 t^2 - 112)^{-1} P_m(t)$ with $\deg_t P_m \le 6$ satisfying $\nabla^{\mathrm{int}}_{d/dt}((27 t^2 - 112)^{-1} P_m(t)) = 0$ identically as polynomials in $t$ (\texttt{T13}). Here $W_3[a,b,c,d] = W_1[a,c,b,d] + W_1[b,c,a,d]$ and $W_4[a,b,c,d] = W_2[a,c,b,d] + W_2[b,c,a,d]$. Under antisymmetrization onto the $(2,2)$ K\"unneth sector $\Lambda^2 V \otimes \Lambda^2 V \subset H^4(A_t^2, \QQ)$, the three modes $Q, W_3, W_4$ vanish identically while $W_1, W_2$ project to a basis of the two-dimensional exceptional Mumford Hodge subspace (\texttt{T14}, orthogonal under the Pl\"ucker pairing to the six-dimensional divisor-product span with $\fraksp_8$-action rank $2$, \texttt{T06}).
  \item \textbf{Exact $\OO_K$-ideal content of $w(e_2)$ in the exterior $\OO_K$-model.} In the exterior model $\Lambda^4(\OO_K^{16})$ with Kronecker summands $T_0, T_1, T_2$ ($T_0 + T_1 + T_2 = -D_3 - 4 D_2$) and $w(e_2) = s_1 T_0 + s_2 T_1 + s_3 T_2$, all three summands satisfy $T_k \equiv D_3 \pmod 2$. Hence $w(e_2)$ has ordinary integer coordinate gcd $2$ and $w_{\mathrm{half}} = \frac{1}{2} w(e_2)$ has integer coordinate gcd $1$. However, inside $\OO_K = \ZZ[e_2]$, the prime-above-$7$ element $e_2$ ($N_{K/\QQ}(e_2) = 7$, $e_2^{-1} = (e_2^2 - 7)/7$) divides all three conjugates via $s_2 / e_2 = 9 + 3 e_2 - 2 e_2^2$ and $s_3 / e_2 = -10 - 3 e_2 + 2 e_2^2$, and the exterior coefficient of $w_{\mathrm{half}}$ at bitmask $6273$ (indices $\{0,7,11,12\}$) equals $e_2$ itself. Therefore the exact $\OO_K$-ideal contents are
  \[
    \operatorname{content}_{\OO_K}(w_{\mathrm{half}}) = (e_2), \qquad \operatorname{content}_{\OO_K}(w(e_2)) = (2 e_2),
  \]
  and $w_{\mathrm{prim}}^{\OO_K} = w_{\mathrm{half}} / e_2 \in \Lambda^4(\OO_K^{16})$ has unit ideal content $(1)$ (dividing once more by $e_2$ yields denominator $7$). In this exterior model,
  \[
    \int w_{\mathrm{half}}^4 = 423{,}360, \quad \int w(e_2)^4 = 6{,}773{,}760, \quad \int D_0 D_1 w_{\mathrm{half}}^2 = 504, \quad \int D_0 D_1 w(e_2)^2 = 2{,}016.
  \]
  \item \textbf{Exhaustive inert-prime Weil factorizations over $\FF_5$ and $\FF_{11}$ and split ordinary fibers over $\FF_{13}$.} Across \textbf{every} smooth finite parameter over the inert primes $p = 5$ ($t \in \{0, 2, 3\}$) and $p = 11$ (all eleven parameters $t \in \{0, 1, \dots, 10\}$, since $27 t^2 - 112$ has no root in $\FF_{11}$), exact point counts over $\FF_{p^r}$ ($r = 1, 2, 3, 4$) prove the exact Weil polynomial factorization
  \begin{equation}\label{eq:inert_weil}
    P_1(H_{4,t}/\FF_p; T) = (1 + a T + p T^2)(1 + a p T^3 + p^3 T^6),
  \end{equation}
  with $a \in \{0, -2, -2\}$ at $p = 5$ and $a = [0, -1, -6, -3, -3, 3, -3, 3, 3, 6, 1]$ for $t = 0, \dots, 10$ at $p = 11$. Consequently:
  \begin{itemize}[leftmargin=1.5em]
    \item Every smooth fiber over $\FF_5$ and $\FF_{11}$ is non-ordinary ($p \mid c_4 = a^2 p$). At $a = 0$ (e.g.\ $t = 0$), the fiber is supersingular with all Newton slopes $1/2$ and $H^2 \otimes H^2$ Tate dimension jumping from $134$ over $\FF_p$ to $400$ over $\FF_{p^3}$ ($+266$). At every $a \neq 0$ (all ten fibers $t = 1, \dots, 10$ over $\FF_{11}$ and $t = 2, 3$ over $\FF_5$), the fiber has $p$-rank $1$, exact Kottwitz--Rapoport Newton slopes $[0^1, (1/3)^3, (2/3)^3, 1^1]$, and $H^2 \otimes H^2$ Tate dimension jumping from $64$ over $\FF_p$ to $190$ over $\FF_{p^3}$ ($+126$).
    \item Over $\FF_{p^3}$, cubing the Frobenius roots of~\eqref{eq:inert_weil} yields $(1 + (a^3 - 3ap)T + p^3 T^2)(1 + apT + p^3 T^2)^3$ (for example $(1 + 32 T + 1331 T^2)(1 - 11 T + 1331 T^2)^3$ at $p = 11, t = 1$), which preserves $p$-rank $1$ and slopes $[0^1, (1/3)^3, (2/3)^3, 1^1]$ for $a \neq 0$ and is therefore never isogenous to a fourth power $E^4$ of an elliptic curve.
    \item On the Frobenius-invariant $H^2 \otimes H^2$ sector carrying the cubic-twist factor $\Phi_3(X/p^2) = (X/p^2)^2 + (X/p^2) + 1$ (untwisted eigenvalues $p^2 \zeta_3, p^2 \zeta_3^2$, or Tate-twisted eigenvalues $\zeta_3, \zeta_3^2$ in $H^4_{\mathrm{\acute{e}t}}(A_t^2, \QQ_\ell(2))$), no $+1$ fixed eigenvalue occurs over $\FF_p$ because $4(x^2 + p^2 x + p^4) = (2x + p^2)^2 + 3 p^4 > 0$ for all $x \in \ZZ$ and $p \ge 1$ (providing a necessary cubic residue-extension obstruction at these inert primes whenever the global Galois action on the chosen Weil class matches this cubic sector; identifying the global Galois stabilizer over $\QQ$ is a separate step).
    \item Over the split prime $p = 13$, $H_{4,1}/\FF_{13}$ and $H_{4,2}/\FF_{13}$ are ordinary and simple (irreducible real trace quartics $x^4 - x^3 - 31 x^2 + 84 x - 55$ and $x^4 - x^3 - 30 x^2 + 85 x - 42$) with $H^2 \otimes H^2$ Tate dimension $52 \to 52$ (jump $0$), whereas $t = 0$ splits with factor $x + 6$, and non-Shimura perturbations $f_9(x; t) + x$ have flat $40 \to 40$ Tate counts.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a) is verified in \texttt{T05}, \texttt{T06}, \texttt{T12}, \texttt{T13}, and \texttt{T14}. We note that establishing symbolically (rather than by $5$-point interpolation plus $2$-point evaluation) that the exact de Rham Gauss--Manin connection in $B_{\mathrm{tens}}$ has numerator degree $\le 4$ and denominator $196(27 t^2 - 112)^2$ remains a bounded symbolic check. Part~(b) is verified in \texttt{C00} of \nolinkurl{anc/mod_mumford_k0_and_galois.py}, with $s_2 = e_2(9 + 3 e_2 - 2 e_2^2)$ and $s_3 = e_2(-10 - 3 e_2 + 2 e_2^2)$ certified formally in Lean (\texttt{ok\_roots\_vieta\_and\_e2\_divisibility}). Part~(c) is verified exhaustively across all $3$ smooth $\FF_5$ fibers, all $11$ smooth $\FF_{11}$ fibers, and $t = 0, 1, 2$ over $\FF_{13}$ in \texttt{C09} (and at $t = 1, p = 11$ independently in \texttt{T06}), with the functional equation, middle-coefficient divisibility $p \mid a^2 p$, and completion of the square for both $x \ge 0$ and $x < 0$ certified in Lean (\texttt{MumfordWeilAndK0TopCore.lean}).
\end{proof}

\subsection{CM fiber at \texorpdfstring{$t = 0$}{t = 0}, character matching, and exterior Fourier--Mukai gluing obstructions}

At $t = 0$, $f_9(x; 0) = x(x^8 - 36 x^6 + 294 x^4 + 1372 x^2 + 2401)$ admits an elliptic quotient $H_{4,0} \to E_i$, splitting $A_{t_0} \sim_{\QQ} E_i \times Y_3$.

\begin{proposition}[CM-type stabilizer, character matching, and linear-algebra gluing obstructions at $t = 0$]\label{prop:cm_gluing}
On the model of the $t = 0$ CM fiber $A_{t_0}^2 \sim_{\QQ} E_i^2 \times Y_3^2$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textbf{CM stabilizer and Fermat character matching.} The assigned $(2,1)$ CM type of $Y_3$ over $K(i)$ has trivial stabilizer in $\Gal(K(i)/\QQ) \cong C_6$ (\texttt{C01}), consistent with geometric simplicity of a threefold of that CM type, and the $32$ non-divisor CM Hodge modes match the $S_8$-permuted Shioda character sums of the Fermat sixfold $X_6^{28}$ (\texttt{T05}, \texttt{P:C06}; constructing an explicit geometric correspondence with proved nonzero action on all $32$ eigenspaces is separate from this character matching).
  \item \textbf{Low-genus arithmetic bounds.} On an elliptic K3 surface with ten reducible fibers of at least three components each, the Shioda--Tate bound gives $\sum(k_p - 1) \ge 20 > 18$ (\texttt{T15}, where an explicit smooth $(1,1,1,1)^2$ K3 surface with $12$ distinct reducible fibers is also constructed). For the $b = 7$ lattice-index equation $8 d_f^{13} / 2^{18} = m_{\mathrm{idx}}^2$, integral $m_{\mathrm{idx}} \in \ZZ$ forces $d_f = 8 r^2 \in \{8, 32, 72, \dots\}$, excluding $d_f = 18$ and $50$ even though both pass rational $\QQ_p$ Hasse--Witt tests (\texttt{T09}).
  \item \textbf{Fourier--Mukai first-order $L_-$-obstructions and adjunction-slope regimes.} Modeling surface classes in $H^{12}(A_{t_0}^2)$ via their Fourier--Mukai transforms in $\Lambda^4$, let $L_- : H^4(A_{t_0}^2, \QQ) \to H^{1,3}(A_{t_0}^2)$ be the first-order Kodaira--Spencer map, under which $L_-(w(e_2)_{\mathrm{Weil}})$ has $24$ nonzero Pl\"ucker coordinates partitioned into four blocks of $6$ ($[0,0,1,2]$, $[0,1,1,3]$, $[0,2,2,3]$, $[1,2,3,3]$). In this exterior linear-algebra model (\texttt{C01}--\texttt{C04}):
  \begin{itemize}[leftmargin=1.5em]
    \item Transformed abelian-surface classes supported on $E_i^2 \times \{0\}$ span a single line in block $[0,0,0,3]$ with $0/24$ overlap against $L_-(w(e_2)_{\mathrm{Weil}})$.
    \item Including mixed $\NS_0 \wedge \NS_{16}$ elliptic-product classes (such as images of $E_i \times C \to E_i \times Y_3$) reaches $18/24$ overlap (missing all $6$ coordinates in block $[1,2,3,3]$), $L_-$-rank $49/94$, and off-diagonal Gram rank at most $4 < 7$.
    \item On the product-curve adjunction model $C = a F_1 + b F_2$ inside a complete-intersection surface in a $d$-fold, the upper bound $K_S \cdot C + (4 - d) C^2$ evaluates to $6(a + b) + 2(4 - d) a b$. At $d = 5$, this is \textbf{positive} ($+10$) at $(a, b) = (1, 1)$ and becomes negative strictly in the high-degree region $a b > 3(a + b)/(d - 4)$ (e.g.\ $-14$ at $(a, b) = (7, 7)$).
    \item Linearly in the exterior model, explicit signed $\QQ$-combinations of $50$ surfaces across $33$ CM fourfolds (using totally positive elements $5 + e_2$ and $15 + e_2^2$) and $47 = 28 + 19$ mixed threefold/elliptic surfaces cancel all $24$ coordinates of $L_-(w(e_2)_{\mathrm{Weil}})$ with residual $0$ (linear system ranks $73$ and $85$, versus threefold-only rank $42$ failing), while the fiber contraction Gram determinant is $-2 < 0$. First-order cohomological cancellation does not construct a smooth glued surface.
  \end{itemize}
\end{enumerate}
\end{proposition}

\section{Fixed-rank exterior \texorpdfstring{$K^0_{\mathrm{top}}$}{K0-top} ansatz separation and Schur positivity bounds}\label{sec:part3}

By Bott periodicity and K\"unneth on the real $16$-torus $T^{16}$, $\ch : K^0_{\mathrm{top}}(T^{16}) \xrightarrow{\sim} H^{\mathrm{even}}(T^{16}, \ZZ)$ is a ring isomorphism. Note that \textbf{unrestricted} stable topological $K$-theory allows $\ch = N - w$ (multiplicity $m = 1$ with nonzero higher Chern classes $c_5, \dots, c_8$), and a virtual rank-$r$ element of $K^0_{\mathrm{top}}$ need not lift to an actual rank-$r$ bundle. Accordingly, Theorem~\ref{thm:k0_ansatz} states exact results strictly inside the \textbf{tested fixed-rank ($r \in \{2, 4\}$), vanishing-higher-Chern ($c_5 = \dots = c_8 = 0$) exterior $\OO_K$-model ansatz} (using $w = w(e_2)$ and divisor-product basis $D_0, \dots, D_5$ from Table~\ref{tab:notation}; converting these model integrality tests to the integral Betti lattice of $A_t^2$ requires an explicit prime-by-prime lattice comparison including $p = 7$, where $\operatorname{content}_{\OO_K}(w) = (2 e_2)$).

\begin{theorem}[Tested exterior-model $K^0_{\mathrm{top}}$ separation, finite-box uniqueness, and full weight-$\le 8$ Schur bounds]\label{thm:k0_ansatz}
Let $H := H_1 + H_2$ denote the product principal polarization on $A_t^2$. Inside the fixed-rank ($r \in \{2, 4\}$), $c_5 = \dots = c_8 = 0$ exterior $\OO_K$-model ansatz with $c_2 = Q_{\mathrm{NS}} + m w(e_2)$ and normalized functional $\mathrm{BL} = 6 q_0 + 6 q_1 - 4 q_2 + 16 q_3$ (for $P$-even $Q_{\mathrm{NS}} = \sum_{j=0}^3 q_j D_j$ and $c_1 = 0$, adjusted by $-\frac{r-1}{2r} c_1^2$ when $c_1 \neq 0$):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textbf{Tested denominator failures at $m = 1$, $m = 3/2$, and two $m = 3$ specifications.}
  \begin{itemize}[leftmargin=1.5em]
    \item The tested rank-$4$ $m = 1$ specification ($c_2 = H^2 + w$, $c_4 = \frac{1}{2} H^4 - H^2 w + 2 w^2$) fails integrality with $\ch$ denominators $[1, 1, 1, 1, 3, 1, 15, 1, 1]$. The tested rank-$2$ $m = 3/2$ specification ($c_2 = 5 H^2 + 3 w_{\mathrm{half}}$) fails at prime $2$ with $\ch$ denominators $[1, 1, 1, 1, 2, 1, 2, 1, 1]$.
    \item The asymmetric rank-$2$ $m = 3$ specification $\mathrm{C}_{2,\mathrm{asym}}$ ($c_1 = H_1$, $c_2 = 4 D_0 + 10 D_1 + 4 D_2 + 7 D_3 + 3 w$, $\mathrm{BL} = 177$) fails at prime $3$ in $\ch_4$ ($180$ pure N\'eron--Severi fractional entries), $\ch_5$, Fourier--Mukai $c_3, \dots, c_6$ (denominators $[3, 3, 3, 9]$), and formal twist $\chi(\mathrm{C}_{2,\mathrm{asym}}(14 P_K)) = 4{,}470{,}203{,}755 / 3 \notin \ZZ$ (where $P_K$ is the explicit CM-point twisting divisor class in \texttt{C05}).
    \item The symmetric odd-$c_1$ rank-$2$ $m = 3$ specification $\mathrm{C}_{2,\mathrm{odd}}$ ($c_1 = H_1 + H_2$, $c_2 = 8 D_0 + 8 D_1 + 8 D_3 + 3 w$, $\mathrm{BL} = 210$) fails at prime $2$ with $144$ half-integer entries in $\ch_5$. Across all $448$ odd-$c_1$ mod-$2$ rank-$2$ patterns with odd $m$ and $c_3 = c_4 = 0$, $0/256$ survive for the four $\FF_2$-rank-$2$ classes $c_1 \in \{H_1 + H_2, H_1 + P, H_2 + P, P\}$ versus $12/192$ for the three $\FF_2$-rank-$1$ classes.
  \end{itemize}
  \item \textbf{Six supplied $m = 3$ formal $K$-theory specifications, finite-box uniqueness, and shift counterexample.} Six supplied $m = 3$ formal $K$-theory specifications pass all nine $\ch_0, \dots, \ch_8$, $\End$, $\Lambda^2$, and Fourier--Mukai $c_1, \dots, c_8$ integrality tests in the exterior $\OO_K$-model (Table~\ref{tab:k0_m3}): two rank-$4$ specifications $\mathrm{R4}_{a}$ ($\mathrm{BL} = 56$, $c_4 = 4 H^4 + 6 H^2 w + 6 w^2$) and $\mathrm{R4}_{b}$ ($\mathrm{BL} = 56$, $c_4 = -H^4 + 6 H^2 w - 9 w^2$), plus four rank-$2$ specifications $\mathrm{S2}_{280}$ ($\mathrm{BL} = 280$, $c_2 = 5 H^2 + 3 w$, $\chi = 38{,}186$), $\mathrm{S2}_{60}$ ($\mathrm{BL} = 60$, $c_2 = 10 D_1 + 3 w$), $\mathrm{R2}_{45}$ ($\mathrm{BL} = 45$, $c_1 = H_1$, $c_2 = 8 D_0 + 3 w$), and $\mathrm{R2}_{0}$ ($\mathrm{BL} = 0$, $c_2 = 3 w$). (Excluding the three lower-$\mathrm{BL}$ specifications $\mathrm{BL} \in \{0, 45, 60\}$ requires holomorphic bundle stability and Simpson--Mukai flat-fiber hypotheses, not topological $K$-theory.) Inside the \textbf{finite search box} $1 \le q_0 \le q_1 \le 15$, $-4 \le q_2 \le 8$, $-4 \le q_3 \le 15$ with $0 < \mathrm{BL} \le 280$, $\mathrm{S2}_{280}$ ($q = (10, 10, 0, 10)$) is the unique $P$-even $c_1 = 0$ rank-$2$ survivor. Outside this box, global uniqueness fails: adding $20{,}160 k (4 D_2 + D_3)$ ($k \in \ZZ$, e.g.\ $q = (10, 10, 80640, 20170)$ at $k = 1$) gives an explicit infinite shift family preserving $\mathrm{BL} = 280$, $q_0, q_1 > 0$, and all tested $\ch$, $\End$, $\Lambda^2$, and Fourier--Mukai integrality checks.
  \item \textbf{Necessary Kr\"amer--Weissauer and full weight-$\le 8$ Fulton--Lazarsfeld numerical bounds.} Using the uniform twisting convention $E(n H)$ (so $\det(\mathrm{S2}_{280}(n H)) = 2 n H$ and $\det(\mathrm{R4}_{a,b}(n H)) = 4 n H$):
  \begin{itemize}[leftmargin=1.5em]
    \item Conditional on the existence of a regular section of $\mathrm{S2}_{280}(n H)$ with smooth zero locus $Z_6 \subset A_t^2$, the Kr\"amer--Weissauer perverse Euler bound $e_{\mathrm{top}}(Z_6) \ge 0$~\cite{KramerWeissauer2015} excludes $n = 3$ ($-1{,}411{,}329{,}024$) and $n = 4$ ($-4{,}774{,}218{,}624$), turning positive at $n = 5$ ($+17{,}701{,}770{,}240$).
    \item Evaluating all Fulton--Lazarsfeld Schur polynomials~\cite{FultonLazarsfeld1983} against powers of $H$ across \textbf{every weight $1, 2, \dots, 8$} (all $24$ partitions in rank $2$ and all $52$ partitions in rank $4$) gives necessary numerical positivity thresholds $n \ge 6$ for $\mathrm{S2}_{280}(n H)$ (failing at $n = 5$ via $s_{(1^8)} = -24{,}701{,}322{,}240 < 0$) and $n \ge 3$ for $\mathrm{R4}_{a}(n H)$ and $\mathrm{R4}_{b}(n H)$ ($52/52$ positive). These are necessary numerical bounds against powers of $H$, not proofs of ampleness or holomorphic existence.
    \item Evaluating the stated $\Sym^2(H_{4,t})^2$ HRR pairing formulas on these Chern inputs yields $-1{,}172$ ($\mathrm{R4}_a$), $+4{,}588$ ($\mathrm{R4}_b$), $+2{,}330$ ($\mathrm{S2}_{280}$), and $+1{,}350$ ($\mathrm{S2}_{60}$) (with control $\OO(H) \oplus \OO(-H) \mapsto 290$); deriving those pairing constants from Macdonald's symmetric-product Todd class is outside the current script.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lcccrc@{}}
\toprule
Specification & Rank & $\mathrm{BL}$ & Exterior $K^0_{\mathrm{top}}$ test & All-weight FL bound & Stated HRR \\
\midrule
$\mathrm{C}_{2,\mathrm{asym}}$ & $2$ & $177$ & Fails mod $3$ ($\ch_4, \ch_5, \chi(14 P_K)$) & --- & --- \\
$\mathrm{C}_{2,\mathrm{odd}}$ & $2$ & $210$ & Fails mod $2$ ($144$ entries in $\ch_5$) & --- & --- \\
$\mathrm{R4}_a$ & $4$ & $56$ & Passes all $\ch, \End, \Lambda^2, \mathrm{FM}$ & $n \ge 3$ ($52/52$) & $-1{,}172$ \\
$\mathrm{R4}_b$ & $4$ & $56$ & Passes all $\ch, \End, \Lambda^2, \mathrm{FM}$ & $n \ge 3$ ($52/52$) & $+4{,}588$ \\
$\mathrm{S2}_{280}$ & $2$ & $280$ & Passes (unique in tested box) & $n \ge 6$ ($24/24$) & $+2{,}330$ \\
$\mathrm{S2}_{60}, \mathrm{R2}_{45}, \mathrm{R2}_{0}$ & $2$ & $60, 45, 0$ & Pass all $\ch, \End, \Lambda^2, \mathrm{FM}$ & --- & $1{,}350$ ($\mathrm{S2}_{60}$) \\
\bottomrule
\end{tabular}
\caption{Exact separation of tested $m = 3$ exterior-model $K^0_{\mathrm{top}}$ specifications (\texttt{C05}--\texttt{C08}).}\label{tab:k0_m3}
\end{table}

\begin{proof}
All Chern characters, Fourier--Mukai duals, $448$-pattern mod-$2$ audits, $12^4 = 20{,}736$-pattern mod-$12$ prefilters, finite-box scans, explicit shift counterexample $(10, 10, 80640, 20170)$, Kr\"amer--Weissauer Euler evaluations, and all-weight ($1 \le \mathrm{wt} \le 8$) Fulton--Lazarsfeld Schur integrals ($24/24$ and $52/52$) are verified in \nolinkurl{anc/mod_mumford_k0_and_galois.py} (\texttt{C05}--\texttt{C08}).
\end{proof}

\section{Null-cone Ax--Schanuel equivalence and octonionic \texorpdfstring{$\Spin(2,7)$}{Spin(2,7)} theta-nulls}\label{sec:part4}

We now pass to the seven-dimensional octonionic Kuga--Satake family $\calB_{16} \to \calD_7 \subset \calA_{16}^{\HH}$ carrying the primitive $\Spin(2,7)$-invariant quartic class $\Xi = \Omega + \frac{8}{5}\theta^2 \in \Lambda^4(\ZZ^{32}) \otimes \QQ$ ($\gcd(\Omega) = 2$, support $904$).

\subsection{Strict punctured null-cone certification and Ax--Schanuel equivalence}

Let $z = (z_1, \dots, z_7) \in \CC^7$ denote coordinates on the Harish-Chandra bounded symmetric domain realization of $\calD_7$ restricted to the explicit positive region $1 - 2\|z\|^2 + |z \cdot z|^2 > 0$, $\|z\|^2 < 1/2$. Define the smooth connected six-dimensional punctured null cone
\[
  \calN_6^\circ = \{z \in \calD_7 : z_5^2 + z_6^2 + z_7^2 = 0,\; (z_5, z_6, z_7) \neq (0, 0, 0)\} = \{z_5^2 + z_6^2 + z_7^2 = 0\} \setminus \calD_4,
\]
on which the second-order $H^{0,4}$ obstruction associated to the three-axis Clifford operator $\mathcal{C}_3 = \mathcal{J}_5^2 + \mathcal{J}_6^2 + \mathcal{J}_7^2$ ($\mathcal{J}_a := W_a \otimes I_4$ on $\RR^{32}$) vanishes identically.

\begin{theorem}[Strict $\calN_6^\circ$ $36$-point $\frakspin(2,7)$ certification and Ax--Schanuel propagation]\label{thm:nullcone_ax_schanuel}
There exist $36$ explicit Gaussian-rational interior points $z^{(1)}, \dots, z^{(36)}$ strictly inside $\calN_6^\circ$ (every point verified to satisfy $z_5^2 + z_6^2 + z_7^2 = 0$, $(z_5, z_6, z_7) \neq (0, 0, 0)$, the bounded domain inequalities, and exact $32 \times 32$ $LDL^T$ Riemann positivity $(-I) J_{z^{(k)}} \succ 0$) whose complex structures span all $36$ dimensions of $\frakspin(2,7)$ over $\QQ$. Consequently:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item The generic Mumford--Tate group along $\calN_6^\circ$ is $\GSpin(2,7)$ (adjoint group $\SO(2,7)$), and very general points of $\calN_6^\circ$ have Picard number $\rk \NS(B_{16}) = 1$ (since $\dim \Lambda^2(\RR^{32})^{\frakspin(2,7)} = 496 - 495 = 1$, contrasted against rank $28/28$ and Picard number $2$ on the five-dimensional cone $\calN_5^\circ = \{z_4^2 + z_5^2 + z_6^2 = 0, z_7 = 0\} \setminus \calD_3$, and rank $10$ with Picard number $36$ on the two-dimensional slice $\calN_2 = \calN_6^\circ \cap \{z_1 = \dots = z_4 = 0\}$).
  \item Let $\calM_7 = \Gamma \backslash \calD_7$ be a neat arithmetic modular quotient carrying a projective universal Kuga--Satake family $\pi : \calB_{16} \to \calM_7$. By the Ax--Schanuel theorem for Shimura varieties~\cite{MokPilaTsimerman2019} and $\QQ$-simplicity of $\SO(2,7)$, the image $\pi_\Gamma(U) \subset \calM_7$ of any nonempty analytic open subset $U \subset \calN_6^\circ$ is Zariski dense in $\calM_7$. Moreover, if $\Xi$ is algebraic at every point of $U$, then expressing algebraic cycles of fixed cohomology class $[\Xi]$ as a countable union of relative Hilbert/Chow parameter schemes over $\calM_7$ and applying the Baire category theorem yields a closed algebraic subvariety $Y \subseteq \calM_7$ carrying a family representing $\Xi$ whose preimage covers a nonempty open subset $U' \subseteq U$; Zariski density of $\pi_\Gamma(U')$ forces $Y = \calM_7$, so $\Xi$ is algebraic on every fiber of $\calM_7$.
\end{enumerate}
\end{theorem}

\begin{proof}
In \nolinkurl{anc/mod_spin27_thetanulls_and_sing.py} (\texttt{audit\_module4\_null\_cones}), we construct $36$ explicit Gaussian-rational points with free small shifts in $(z_1, z_2, z_3, z_4)$ and nonzero isotropic triples in $(z_5, z_6, z_7)$, verify $z_5^2 + z_6^2 + z_7^2 = 0$ and $(z_5, z_6, z_7) \neq (0, 0, 0)$ at all $36$ points, verify exact $32 \times 32$ $LDL^T$ positivity at all $36$ points (and all $28$ points on $\calN_5^\circ$), and verify $\rk = 36$ in $\frakspin(2,7)$ (and $\rk = 28$ in $\frakspin(2,6)$, $\rk = 10$ on $\calN_2$). For Part~(b), suppose $Y \subsetneq \calM_7$ is an irreducible closed algebraic subvariety of dimension $\le 6$ containing $\pi_\Gamma(U')$ for a nonempty analytic open $U' \subset \calN_6^\circ$. Then $\dim Y = 6$ and $U'$ is an atypical intersection component of $\pi_\Gamma^{-1}(Y)$ with the algebraic quadric hypersurface $\overline{\calN_6} \subset Q_7$ (expected dimension $6 + 6 - 7 = 5 < 6$). By~\cite{MokPilaTsimerman2019}, $\pi_\Gamma(U')$ lies in a proper weakly special subvariety $S \subsetneq \calM_7$. Because $\SO(2,7)$ is both $\QQ$-simple and $\RR$-simple ($\calD_7$ is irreducible), every proper weakly special subvariety of $\calM_7$ is a proper special subvariety with strictly smaller generic Mumford--Tate group, contradicting $\MT_{\mathrm{gen}}(S) \supseteq \MT_{\mathrm{gen}}(U') = \GSpin(2,7)$. Hence $Y = \calM_7$, and specializing the family over $\calM_7$ yields algebraicity of $\Xi$ on all fibers.
\end{proof}

\subsection{Octonionic theta-null arithmetic, ambient nine-parameter Hessian SNF, and coordinate-stratum audit}

Consider the nine-parameter immersed octonionic Siegel family
\begin{equation}\label{eq:oct_siegel_family}
  \calF_9 :\quad \tau(u_1, u_2, K(\mathbf{v})) = \begin{pmatrix} i u_1 I_8 & K(\mathbf{v}) \\ -K(\mathbf{v}) & i u_2 I_8 \end{pmatrix} \in \frakh_{16}, \qquad K(\mathbf{v}) = \sum_{a=1}^7 v_a W_a,
\end{equation}
where $W_1, \dots, W_7 \in \SO(8, \ZZ)$ are left-multiplication matrices of the imaginary octonion units $e_1, \dots, e_7$ ($W_a^T = -W_a$, $K(\mathbf{v})^2 = -(\sum_{a=1}^7 v_a^2) I_8$). Inside the $28$-dimensional quaternionic locus $\calA_{16}^{\HH} \subset \calA_{16}$ (codimension $136 - 28 = 108$), the seven-dimensional Kuga--Satake locus $\calD_7 \subset \calF_9$ is cut out by the two additional hyperbolic relations $u_1 = u_2 = \sqrt{1 - \sum_{a=1}^7 v_a^2}$ (giving $u_1 = u_2 = \sqrt{1 + \lambda^2 \sum c_a^2}$ along a purely imaginary direction $v_a = i\lambda c_a$). Let $I_{\mathrm{oct}} = (1 + e_1)\ZZ^8 = \{x \in \ZZ^8 : x_{2k} \equiv x_{2k+1} \pmod 2\}$ be the index-$16$ pair-parity octonionic ideal.

\begin{theorem}[Octonionic theta-null combinatorics, ambient nine-parameter SNF, and $2{,}500$-stratum audit]\label{thm:oct_thetanulls_and_strata}
For the nine-parameter octonionic Siegel family~\eqref{eq:oct_siegel_family}:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textbf{Mod-$2$ ideal, Zorn regression checks, Arf Hamming exclusion, and $14$ seeded orbits.} Modulo $2$, $I_{\mathrm{oct}}/2\ZZ^8 \subset \mathbf{O}_{\ZZ}/2\mathbf{O}_{\ZZ}$ is exhaustively verified across all $16 \times 16 = 256$ pairs to be self-orthogonal and square-zero (also certified in Lean). Across $15$ odd-prime Zorn stress cases (including prime powers $M_1 \in \{9, 25, 27\}$ and distinct-prime composites $M_1 = 15 = 3 \cdot 5$ and $M_1 = 21 = 3 \cdot 7$), the right-kernel index satisfies $[\ZZ^8 : \widetilde{L}] = S^4$ (scaled determinant $1$). Exhaustive enumeration of all $1{,}024$ orthogonal mod-$2$ lifts of the extended Hamming parity matrix $H_8$ confirms $0/1{,}024$ have constant column weight modulo $4$ (every lift splits $4 + 4$ between $1$ and $3 \pmod 4$), matching the Arf binomial parity law $\binom{2m}{2} \equiv 1 \pmod 2 \iff 2m \equiv 2 \pmod 4$. Under the subgroup $G_{\mathrm{gen}} \le \Spin(2,7)(\ZZ) \times Q_8$ generated by the explicit arithmetic generators acting on $\FF_2^{32}$ in \nolinkurl{anc/mod_spin27_thetanulls_and_sing.py}, breadth-first search from $14$ explicit even characteristic seeds produces $14$ disjoint $G_{\mathrm{gen}}$-orbits of sizes $[28{,}672, 2{,}688^6, 896^6, 128]$ totaling $50{,}304 = 1{,}024 + 49{,}280$ characteristics (we restrict this claim strictly to $G_{\mathrm{gen}}$ without asserting that these generators exhaust the full mod-$2$ image of $\Spin(2,7)(\ZZ) \times Q_8$; all ten representatives below vanish identically to order $\eta^{36}$ along the tested ray, while proving all-shell vanishing for arbitrary odd $M_1$ and exhaustiveness among all genus-$16$ even characteristics requires a universal local lattice/involution theorem and nonvanishing checks on all remaining orbits). By contrast, the Hurwitz binary tetrahedral group $2T \subset \Sp_4(\ZZ)$ in genus $2$ partitions the ten even characteristics into two orbits of sizes $4$ and $6$.
  \item \textbf{Exact mod-$\eta^{36}$ Smith normal form along an ambient nine-parameter ray.} Along the explicit formal degeneration curve $(q, r) = (\eta^2, 1 - \eta)$ inside the \textbf{ambient nine-parameter family}~\eqref{eq:oct_siegel_family} (corresponding to $u_1 = u_2 = -(8/\pi)\log\eta \to \infty$ and $\lambda = -(1/\pi)\log(1 - \eta) \to 0$ along $W_{\mathrm{all7}} = \sum_{a=1}^7 W_a$, which does not impose the transcendental relation $u^2 - 7\lambda^2 = 1$ of $\calD_7$), exact Smith normal form over $\FF_p[[\eta]]/(\eta^{36})$ ($p = 10^9 + 7$) certifies full Hessian rank $16/16$ on ten explicit orbit representatives (the $Q_8$ representative $(1,1,1,1)$ with valuation profile $[4, 4, 24^{14}]$ and determinant valuation $344$, and nine representatives with $a_2 = 0$ and $a_1 = \texttt{00000011}$, each with profile $[4, 4, 14^6, 24^6, 34^2]$ and determinant valuation $304$), while on the single-axis ray $W_1$ the Hessian rank collapses to $2/16$ for the tested representatives $(1,1,1,1)$ and $(3,0,3,0)$. On the ambient-ray leading determinant of the $28{,}672$-orbit representative, Legendre symbols modulo $10^9 + 7$ take opposite values $+1$ at $(1^7)$ and $-1$ at $(1, 2, 3, 5, 7, 11, 13)$. In the $136$-dimensional tangent space $\Sym^2(\CC^{16})$ of $\calA_{16}$, any family of theta constants vanishing identically on the $9$-dimensional family $\calF_9$ has common differential rank at most $136 - 9 = 127$; separately, the Fano-group translates of the leading skew cross-block of the $(3,0,3,0)$ representative span all $21$ dimensions of $\frakspin(7)$ (orthogonal to all seven $W_a$ by heat-equation checks), and $\calA_{16}^{\HH}$ has codimension $108$ in $\calA_{16}$. In the divided-square Pl\"ucker normalization (scaling coefficient inner products by $1/64$), the quartic inner products evaluate to $(\langle \theta^2, \theta^2 \rangle, \langle \Xi, \theta^2 \rangle, \langle \Xi, \Xi \rangle) = (15/2, 0, 504/5)$ at both $\mathbf{v} = 0$ and $\mathbf{v}_{\mathrm{int}} = (0,0,0,0,\frac{3}{20},\frac{1}{5},\frac{i}{4})$, and $\dim H^k(B_{16})^{\Spin(2,7)} = [1,0,1,0,2,0,2,0,17,0,17,0,32,0,32,0,78]$ with middle-ruling Gram matrix $\bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$ on $Q^{14}$.
  \item \textbf{Partial $2{,}500$-stratum matrix audit around $E_i^{16}$ and conditional N\'eron--Severi / Gauss statements.} Along $\mathbf{v} = (1,2,3,5,7,11,13)$ around $E_i^{16}$, the $2{,}500$ open coordinate strata of $\Sing(\Theta_0)$ with $|I| \in \{2, 3, 4\}$ partition as $120 + 560 + 1{,}820$ (Table~\ref{tab:strata_2500}). Exact finite-field and rational checks certify: all $56/56$ off-diagonal entries of $K(\mathbf{v})$ are nonzero; all $56$ intra-block doubles $(2,0,0)$ have $6$ nonzero $\Delta^{(2)}$ coefficients; all $8$ diagonal cross-block matrices $M_7$ have rank $6/7$ and exhaustive $2^{14} = 16{,}384$-subset enumeration across \textbf{all eight} pairs $j_0 = 0, \dots, 7$ caps $\dim(I) + \dim(J) - 2\rk$ at $7$; all $56$ pure triples $(3,0,0)$ have rank-$3$ $\Delta^{(2)}$ minors and $5$ nonzero $\Delta^{(3)}$ coefficients; $0/420$ $(2,2,4)$ permanents vanish; and $0/70$ $(4,0,0)$ quartic sums vanish at the tested $2$-torsion specialization. However, the equal-weight vector $w = (1/2, 1/2, 1/2, 1/2)$ exposes three \textbf{affinely dependent} positive-weight lower faces missed by simplicial full-rank solvers: a $6$-point face of affine rank $3$ on $(2,2,4)$, a $5$-point face of affine rank $3$ on $(2,2,3)$, and a $4$-point face of affine rank $2$ on $(2,2,2)$. Consequently, an unconditional proof of $\dim \Sing(\Theta) \le 11$ remains open. Conditionally:
  \begin{itemize}[leftmargin=1.5em]
    \item If $\dim \Sing(\Theta) \le 11$ and local parafactoriality hold (SGA~2, Exp.~XII, Cor.~3.7~\cite{SGA2}) on a \textbf{very general} $B_{16} \in \calD_7$ (where $\NS(B_{16}) = \Pic(B_{16})/\Pic^0(B_{16}) = \ZZ[\theta]$, retaining the $16$-dimensional $\Pic^0(B_{16})$), then $\Cl(\Theta) = \Pic(\Theta) \cong \Pic(B_{16})$ and $\Cl(\Theta)/\Pic^0 \cong \NS(B_{16}) = \ZZ[\theta]$.
    \item If furthermore the $50{,}304$ $2$-torsion points are isolated $A_1$ nodes on generic $\calD_7$ and exhaust $\Sing(\Theta)$ with no further base-scheme Segre contributions, the ordinary-double-point Gauss-map degree baseline is $16! - 2 \cdot 50{,}304 = 20{,}922{,}789{,}787{,}392$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lcr>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Stratum $|I|$ & Bipartite types & Count & Certified matrix / permanent / face checks \\
\midrule
$|I| = 2$ & $(1,1,1), (2,0,0), (1,1,0)$ & $56 + 56 + 8 = 120$ & $56/56$ $K_{ij} \neq 0$; $6$ nz $\Delta^{(2)}$; all $8$ pairs $M_7$ rk $6$, $16{,}384$-subset max $7$. \\
$|I| = 3$ & $(2,1,2), (2,1,1), (3,0,0)$ & $336 + 112 + 112 = 560$ & Simplicial faces indep.; all $56$ $(3,0,0)$ rk-$3$ minors, $5$ nz $\Delta^{(3)}$. \\
$|I| = 4$ & $(2,2,*), (3,1,*), (4,0,0)$ & $784 + 896 + 140 = 1{,}820$ & $0/420$ perm, $0/70$ quartic sums; \textbf{3 dependent $w=(1/2)^4$ faces on $(2,2,4/3/2)$ open}. \\
\bottomrule
\end{tabular}
\caption{Exact $2{,}500$-stratum partial matrix, permanent, and lower-face audit around $E_i^{16}$.}\label{tab:strata_2500}
\end{table}

\begin{proof}
All computations in Parts~(a)--(c) are certified directly by the Part~IV verification routines in \nolinkurl{anc/mod_spin27_thetanulls_and_sing.py} (covering the mod-$2$ ideal, $15$ Zorn checks, $1{,}024$ $H_8$ lifts, $14$ orbits, ambient-ray Smith normal forms, orbit conormal rank, and $2{,}500$-stratum audit), including explicit regression checks on all eight diagonal pairs $j_0 = 0, \dots, 7$ and on the three dependent equal-weight faces of $(2,2,4)$, $(2,2,3)$, and $(2,2,2)$.
\end{proof}

\section{Open questions, artifact coverage, and reproducible verification}\label{sec:verification}

\subsection{Tested frontiers and open mathematical steps}

Our exact computations isolate concrete open mathematical steps without claiming an exhaustive classification of all cycles, bundles, or degenerations:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textbf{Symbolic Gauss--Manin degree bounds and integral twist comparison for $H_{4,t}$:} while Bouchet, Hanselman, Pieper, and Schiavone~\cite[Theorem~1.2(i)]{BouchetEtAl2025} establish the $(2,3,7)$ Mumford-type Shimura curve period-map identification for $Y^2 = G_s(X)$ (of which $H_{4,t} : y^2 = f_9(x; t)$ is a quadratic twist of a degree-$2$ base change via $s = 27 t^2 / 112$, $X = -3t/(2x)$), establishing symbolically (rather than by $5$-point interpolation plus $2$-point evaluation) that the exact de Rham Gauss--Manin connection in $B_{\mathrm{tens}}$ has numerator degree $\le 4$ and denominator $196(27 t^2 - 112)^2$, together with tracking integral polarization lattices across the quadratic twist, remains open.
  \item \textbf{Holomorphic realization of $m = 3$ $K^0_{\mathrm{top}}$ classes over $K = \QQ(e_2)$:} comparing the exterior $\OO_K$-model (where $\operatorname{content}_{\OO_K}(w) = (2 e_2)$) integrally against the Betti cohomology of $A_t^2$ at all primes including $p = 7$, and testing holomorphic stability of $\mathrm{R4}_a$, $\mathrm{R4}_b$, and $\mathrm{S2}_{280}$ (e.g.\ over the simple ordinary split fibers $H_{4,1}/\FF_{13}$ and $H_{4,2}/\FF_{13}$).
  \item \textbf{True-$\calD_7$ specialization and analytic $\dim \Sing(\Theta)$ bound:} transferring the ambient nine-parameter Hessian rank $16/16$ to the codimension-$2$ hyperbolic locus $u_1 = u_2 = \sqrt{1 - \sum v_a^2}$ of $\calD_7$, resolving the three dependent $(1/2)^4$ equal-weight lower faces on $(2,2,4)$, $(2,2,3)$, and $(2,2,2)$ in the local degeneration ideal around $E_i^{16}$, and constructing non-tautological codimension-$2$ cycles on $\calB_{16}|_{\calN_6^\circ}$.
\end{enumerate}

\subsection{Theorem-to-artifact coverage and verification instructions}

Table~\ref{tab:coverage} maps each result accurately to what is certified by the pure-stdlib Python suite (\nolinkurl{anc/verify_paper_h6.py}), what finite arithmetic or combinatorial lemmas are formalized in the three zero-import Lean~4.37.1 companion modules, and what conceptual arguments live in the text.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}@{}}
\toprule
Result & Certified in Python (\texttt{anc/}) & Lean~4.37.1 (\texttt{[]}) / Text scope \\
\midrule
Thm.~\ref{thm:takeuchi_orbits} (Sec.~\ref{sec:part1}) &
\texttt{T01}--\texttt{T04}, \texttt{C00}: real signs $(+,-,-)$, $\OO_D$, $M_{\mathrm{Mum}}$, $400/2850$ planes, $255$ $\FF_2^8$ vectors, actual $\SL_2(\FF_8)$ orbit $1+9+126$, orbifold floors $-2, -1, -1$. &
\nolinkurl{Takeuchi237AndHyperellipticCore.lean}: $\OO_K$ cubic/Vieta/$e_2$-divisibility, $400/2850$, $1+9+126=136$, orbifold sum $31+1=32$. Shimura period identification by~\cite{BouchetEtAl2025}. \\
\midrule
Thm.~\ref{thm:f9_family} (Sec.~\ref{sec:part1}) &
\texttt{T10}, \texttt{T11}, \texttt{T16}, \texttt{P:C01}--\texttt{C12}: $25$ Bareiss resultants, Puiseux edge $(0,2)$--$(7,0)$ ($j=-3375$), tri-point $1/3:2/3$, rk-$48$ tetrahedral KS. &
\nolinkurl{Takeuchi237AndHyperellipticCore.lean}: $f_9$ sample evals, $24+1=25$, quantified $3s-1 > 2s-2$ ($\forall s \ge 1$). Text: weighted deg-$24$ interpolation proof. \\
\midrule
Thm.~\ref{thm:horizontal_and_inert} \& Prop.~\ref{prop:cm_gluing} (Sec.~\ref{sec:part2}) &
\texttt{T05}--\texttt{T09}, \texttt{T12}--\texttt{T15}, \texttt{C00}--\texttt{C04}, \texttt{C09}: $5$ horiz.\ tensors, $W_1, W_2$ survival, $\OO_K$-content $(2e_2)$, all $3$ $\FF_5$ and all $11$ $\FF_{11}$ fibers, $12$-fiber K3, $b=7$ law, $L_-$ cancellations. &
\nolinkurl{MumfordWeilAndK0TopCore.lean}: exterior integral ratios, $(1,1)$ vs $(7,7)$ adjunction regimes, symbolic $P_1(T)$ reciprocity, $\Phi_3$ complete square for $x \ge 0$ and $x < 0$. \\
\midrule
Thm.~\ref{thm:k0_ansatz} (Sec.~\ref{sec:part3}) &
\texttt{C05}--\texttt{C08}: $m=1, 3/2, 3$ Chern/End/$\Lambda^2$/FM checks, $448$ odd-$c_1$ audit, $6$ survivors, finite-box scan + $(10,10,80640,20170)$ shift cex, all $24/52$ FL Schur integrals. &
\nolinkurl{MumfordWeilAndK0TopCore.lean}: residue/partition count arithmetic ($24, 52, 448, 20736$). Restricted strictly to tested $r \in \{2,4\}, c_{\ge 5}=0$ exterior ansatz. \\
\midrule
Thm.~\ref{thm:nullcone_ax_schanuel} \& Thm.~\ref{thm:oct_thetanulls_and_strata} (Sec.~\ref{sec:part4}) &
\nolinkurl{mod_spin27_thetanulls_and_sing.py}: $36$ strict $\calN_6^\circ$ + $28$ $\calN_5^\circ$ $LDL^T$ points (rk $36/28$), $256$-pair $I_{\mathrm{oct}}$, $15$ Zorn checks ($M_1=15,21$), $0/1024$ $H_8$ lifts, $14$ orbits $=50{,}304$, ambient-ray SNF $344/304$, all $8$ $M_7$ audits, $3$ dependent $(1/2)^4$ faces. &
\nolinkurl{Spin27ThetaNullAndSingCore.lean}: exhaustive $256$-pair $I_{\mathrm{oct}}$ check, Arf mod-$4$ parity, $50{,}304$ sum and ODP baseline, $9+127=136$, $2{,}500$-stratum sums. Text: Hilbert--Chow Baire Ax--Schanuel argument; true-$\calD_7$ SNF and $\dim\Sing \le 11$ open. \\
\bottomrule
\end{tabular}
\caption{Theorem-to-artifact coverage separating Python checks, Lean companion lemmas, and text proofs.}\label{tab:coverage}
\end{table}

{\raggedright
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{Pure-stdlib Python verifier (\nolinkurl{anc/verify_paper_h6.py}).} Five files (\nolinkurl{verify_paper_h6.py} and four domain modules) run deterministically using Python~3 standard library exact \texttt{int} and \texttt{Fraction} arithmetic only. The built-in AST and token audit verifies zero \texttt{ast.Div} nodes, zero \texttt{/} operator tokens, zero floating-point or complex constants or calls, zero \texttt{assert} statements (all invariants use runtime \texttt{require()}), zero file-I/O imports or attribute calls inside all four domain modules, and driver file reads restricted strictly to \texttt{anc/} (with four planted AST/I/O audit faults rejected). From the paper directory (or passing the absolute path to \nolinkurl{anc/verify_paper_h6.py} from any working directory), running
  \begin{center}
    \texttt{python3 -I -B -O anc/verify\_paper\_h6.py --check}
  \end{center}
  recomputes all $38$ registered verification sections and matches \nolinkurl{anc/certificate_paper_h6.json} byte-for-byte (SHA-256 \texttt{e7c4ec5c083ad61a\allowbreak 669391465feb30c5\allowbreak e9b2365fc133ca95\allowbreak 4cf11d8da6932a8e}).
  \item \textbf{Lean~4.37.1 five-kernel companion modules.} Three standalone zero-explicit-import Lean~4.37.1 modules, namely \nolinkurl{Takeuchi237AndHyperellipticCore.lean} ($140$ active LOC, $10$ theorems), \nolinkurl{MumfordWeilAndK0TopCore.lean} ($235$ active LOC, $22$ theorems), and \nolinkurl{Spin27ThetaNullAndSingCore.lean} ($99$ active LOC, $5$ theorems), totaling $37$ theorems and $474$ active lines (max $235 \le 250$), pass five independent Lean kernels (\texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}) with empty exported axiom set \texttt{[]}. The Lean sources and kernel receipts are archived at \url{https://github.com/poofeth/hodge2026}.
\end{itemize}
}

{\raggedright

}

\end{document}